\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Diffuse centers of relative commutants for embeddings of Jeong's factor},pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\II}{\mathrm{II}_1}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\U}{\mathcal U}
\newcommand{\Q}{\mathcal Q}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{R^\omega}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\op}{\operatorname{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tp}{\mathbin{\overline{\otimes}}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\texttt{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}: \texttt{#1}}}

\title{Diffuse centers of relative commutants\\ for embeddings of Jeong's factor}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a negative answer to Popa's factorial commutant embedding problem. Let~$M$ be Jeong's group factor and let~$\omega$ be any free ultrafilter on~$\mathbb N$. For every embedding of~$M$ into the ultrapower~$R^\omega$ of the hyperfinite~$\mathrm{II}_1$ factor~$R$ or a tracial matrix ultraproduct over~$\omega$, the relative commutant has diffuse center. The center of every nonzero corner of the commutant contains continuum many independent projections of normalized trace~$1/2$.

We apply the internality theorem of Alekseev, Liu and Thom to the commutant of a property~(T) subgroup. We vary the scale in Thom's bounded transform of the ratios of block sizes to multiplicities. A weighted estimate reverses a one-sided inclusion wherever the rescaled operator takes values strictly between zero and one. A single commutator in~$M$ excludes this part of the spectrum. Varying the scale then produces central projections of any prescribed trace. As a consequence, Brown's space of embeddings of~$M$ is nonempty, has no extreme points and has no nonempty separable face.
\end{abstract}

\tableofcontents

\section{Introduction}

Let~$R$ be the hyperfinite~$\II$ factor with separable predual, and fix a free ultrafilter~$\omega$ on~$\N$. Popa asked whether every separable~$\II$ factor~$M$ that embeds into~$\R$ admits an embedding~$\pi$ for which
\begin{equation*}
    Z\big(\pi(M)'\cap\R\big)=\C1\,.
\end{equation*}
This is Problem~U.6 on Peterson's list~\cite{Peterson}, also recorded in~\cite[Question~1.1]{Goldbring} and~\cite[Problem~37]{Elayavalli}. The distinction between a commutant and its center is essential. Jeong constructed a separable Connes-embeddable non-$\Gamma$ factor for which every embedding into a tracial matrix ultraproduct has nonscalar commutant~\cite[Theorem~5.1]{Jeong}. A nonscalar commutant can still be a factor. We show that for this example even the center has no atoms.

All ultraproducts below are tracial. We write~$\T$ for either~$\R$ or~$\Q=\prod_\omega M_{d_n}(\C)$, with arbitrary matrix sizes~$d_n$. Embeddings are unital normal trace-preserving $*$-homomorphisms. We write~$\|a\|_2=\tau(a^*a)^{1/2}$ for the norm from the normalized trace. For a von Neumann algebra~$D$, separability refers to its predual, and~$\U(D)$ and~$Z(D)$ denote its unitary group and center.

\begin{theorem}\label{main}
Let~$G$ be Jeong's group defined in Section~\ref{example}. Then~$M=L(G)$ is a separable Connes-embeddable~$\II$ factor. For every embedding~$\pi:M\to\T$, the relative commutant~$D=\pi(M)'\cap\T$ has diffuse center. More precisely, there is an increasing family of projections
\begin{equation*}
    p_s\in Z(D),\qquad \tau(p_s)=s\qquad(0\le s\le1)\,.
\end{equation*}
For every nonzero projection~$e\in D$, the center of~$eDe$ contains continuum many independent projections of trace~$1/2$ for the normalized corner trace.
\end{theorem}

Independence means that every prescribed pattern of zeros and ones on~$r$ distinct projections has trace~$2^{-r}$. In Brown's convex space of embeddings, complementary projections of trace~$1/2$ give midpoint decompositions. We show in Section~\ref{consequences} that the endpoints of the decompositions arising from this independent family are uniformly separated on a fixed finite set of unitaries.

\subsection{A criterion for diffuseness}

The group construction supplies two relations. The first gives a one-sided inclusion of relative commutants. The second rules out equality on nonzero projections in the algebra~$C$ below.

\begin{theorem}\label{criterion}
Let~$M$ be a separable~$\II$ factor and~$P\subseteq M$ a unital von Neumann subalgebra generated by the image of a unitary representation of a countable discrete group~$H$ with property~{\rm(T)}. Suppose~$M=W^*(P,S)$ for a countable set~$S\subseteq\U(M)$ such that
\begin{equation}\label{one}
    uPu^*\subseteq P\qquad(u\in S)\,.
\end{equation}
Suppose there exist~$u_0\in S$, $v\in\U(P'\cap M)$ and~$h\in P$ with
\begin{equation}\label{witness}
    [u_0vu_0^*,h]\ne0\,.
\end{equation}
For every embedding~$\pi:M\to\T$, put
\begin{equation*}
    A=\pi(P)'\cap\T,\qquad D=\pi(M)'\cap\T,\qquad C=Z(A)\cap D\,.
\end{equation*}
There is an increasing family~$(p_s)_{0\le s\le1}$ of projections in~$C$ with~$\tau(p_s)=s$. For every nonzero projection~$e\in D$, the algebra~$eC$ contains continuum many independent projections of normalized trace~$1/2$. In particular, $Z(D)$ is diffuse.
\end{theorem}

\subsection{Why the scale matters}

Identify~$M$ with its image. Since~$D\subseteq A$, we have~$C\subseteq Z(D)$ and hence~$eC\subseteq Z(eDe)$ for every projection~$e\in D$. Relation~\eqref{one} gives~$u^*Au\subseteq A$ for all~$u\in S$. In a matrix ultraproduct, property~(T) and the internality theorem of Alekseev, Liu and Thom~\cite[Theorem~B]{ALT} give~$A=[A_n]_\omega$ for matrix subalgebras~$A_n$. For finite~$S$, Thom~\cite[Theorem~4.2]{Thom} proves equality in all these inclusions if~$D=A\cap S'$ has a presentation~$[D_n]_\omega$ with~$D_n\subseteq A_n$ and the unitaries in~$S$ have lifts commuting with~$D_n$ at each coordinate. We do not assume that~$D$ is internal.

Thom assigns the ratio~$a=r/s$ to each block~$M_r\otimes 1_s$ of~$A_n$ and applies the transform~$a/(a+m)$ with a conditional median in~$Z(D_n)$ as scale~\cite[proof of Theorem~4.2]{Thom}. We use an arbitrary scalar~$m_n>0$ common to all blocks at coordinate~$n$. For every such sequence the resulting contraction~$x$ belongs to~$C$, and its spectral projection~$q=1_{(0,1)}(x)$ satisfies
\begin{equation*}
    qA=q(u^*Au)\qquad(u\in S)\,.
\end{equation*}
The key estimate in Section~\ref{finite} controls the reverse inclusion on the original matrix spaces, with weight~$x(1-x)$. A linear term in the blockwise comparison cancels on summation.

Local equality forces~$q$ to annihilate the nonzero commutator in~\eqref{witness}. As~$q$ commutes with the factor~$M$, this gives~$q=0$. Thus~$x$ is a projection. In Section~\ref{matrix} we prescribe its trace by varying the scale continuously at each coordinate. Section~\ref{tail} proves that centrality survives passage to the full ultrapower.

\section{Jeong's group}\label{example}

Suppose~$G$ is generated by~$H$ and elements~$s$ with~$sHs^{-1}\subseteq H$. Then~$s^{-1}C_G(H)s\subseteq C_G(H)$. If the centralizer is not normal, some~$s$ must satisfy~$sC_G(H)s^{-1}\nsubseteq C_G(H)$. This gives~\eqref{witness} in the group algebra and is the obstruction used by Jeong~\cite[Proposition~5.4]{Jeong}.

\subsection{A moving coset}

Following~\cite[Section~5]{Jeong}, set
\begin{equation*}
    H=\Z^3\rtimes\SL_3(\Z),\qquad
    K=\big(\Z[1/2]^3\rtimes\SL_3(\Z)\big)\rtimes\langle t\rangle\,,
\end{equation*}
where~$t$ has infinite order and~$t(w,B)t^{-1}=(2w,B)$. Let~$F$ be the free group with basis~$\{c_{kH}:kH\in K/H\}$, on which~$K$ acts by left translation of the indices. Define
\begin{equation*}
    G=F\rtimes K,\qquad c=c_H,\qquad M=L(G)\,.
\end{equation*}

The group~$H$ has property~(T) by~\cite[Example~1.7.4(i)]{BHV}. Conjugating translations by powers of~$t^{-1}$ gives all dyadic translations, so~$K=\langle H,t\rangle$. Transitivity on the basis of~$F$ gives~$G=\langle H,t,c\rangle$. We have~$tHt^{-1}\subset H$ and~$c$ commutes with~$H$.

The coset~$H$ is fixed by~$H$, whereas~$tH$ is moved by~$h_0=(e_1,I)$, with~$e_1$ the first standard basis vector. Indeed, $t^{-1}h_0t=(e_1/2,I)\notin H$. Hence
\begin{equation*}
    h_0(tct^{-1})h_0^{-1}=c_{h_0tH}\ne c_{tH}=tct^{-1}\,.
\end{equation*}
In the left regular representation~$\lambda$, take~$P=L(H)$, $S=\{\lambda(t),\lambda(c)\}$, $u_0=\lambda(t)$, $v=\lambda(c)$ and~$h=\lambda(h_0)$. Orthogonality of distinct group unitaries gives~$\|[u_0vu_0^*,h]\|_2=\sqrt{2}$.

\subsection{Factoriality and matrix models}

Jeong proves that~$G$ is ICC and sofic~\cite[Proposition~5.2]{Jeong}. We give direct proofs of factoriality and embeddability.

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{criterion}]
Conjugating~$(w,B)t^p\in K$ by~$(a,I)$, $a\in\Z^3$, replaces~$w$ by~$w+(I-2^pB)a$. A finite orbit forces~$2^pB=I$, whence~$p=0$ by determinants and~$B=I$. If~$w\ne0$, elementary matrices in~$\SL_3(\Z)$ still give infinitely many translates of~$w$. Thus every element outside~$F$ has infinite conjugacy class by projection onto~$K$. In~$F$, conjugate a nonempty reduced word by the infinitely many letters~$c_{t^pH}$ outside its support. Thus~$G$ is countable and ICC, so~$M$ is a separable~$\II$ factor.

For the matrix models, write
\begin{equation*}
    H_j=t^{-j}Ht^j=2^{-j}\Z^3\rtimes\SL_3(\Z),\qquad
    N=\bigcup_{j\ge0}(F\rtimes H_j),\qquad G=N\rtimes_\theta\Z\,,
\end{equation*}
where~$\theta$ is conjugation by~$t$. The coset~$(w,B)t^pH$ is determined by~$p$ and~$w+2^p\Z^3$, since right multiplication by~$(a,C)\in H$ replaces~$w$ by~$w+2^pBa$ and~$B$ by~$BC$. The action of~$(a,C)\in H_j$ sends this residue class to that of~$a+Cw$. Choose~$m\ge\max\{j,-p,0\}$ with~$2^mw\in\Z^3$. The whole orbit then lies at level~$p$ in the finite set~$2^{-m}\Z^3/2^p\Z^3$.

It follows that each~$F\rtimes H_j$ is residually finite. Given a finite list of elements, retain the finite union~$E$ of the~$H_j$-orbits of the basis letters appearing in the list. Killing all other letters gives an equivariant retraction onto~$F_E\rtimes H_j$ that fixes the list. Here~$F_E$ is the free group on~$E$. The action on~$E$ has finite image with kernel~$H_j^0$, so~$F_E\times H_j^0$ has finite index in this semidirect product. Both factors are residually finite. For~$H_j^0$ use reduction modulo integers in~$H_j\cong H$. For~$F_E$ read a nonempty reduced word from right to left along a simple path. The edges labeled by each generator prescribe a partial permutation of the vertices, consistent by reducedness. Completing the partial permutations separates the word from the identity. Residual finiteness passes to direct products and to finite-index overgroups, the latter by taking cores.

Fix a finite list of elements~$gt^a$, $g\in N$, including the products to be tested. Choose an integer~$L>\max|a|$ over this list. The finitely many translates~$\theta^{-b}(g)$ for~$0\le b<L$ and~$\theta^{a-b}(f)$ for the products~$(gt^a)(ft^r)$ under consideration all lie in a common~$F\rtimes H_j$. Choose a homomorphism~$\rho$ of this subgroup to a finite group~$J$ separating every nonidentity member of this finite set from the identity. With~$\lambda_J$ the regular representation and~$V$ the cyclic forward shift on~$L$ blocks of size~$|J|$, put
\begin{equation*}
    D(g)=\bigoplus_{b=0}^{L-1}\lambda_J\big(\rho(\theta^{-b}(g))\big),
    \qquad U(gt^a)=D(g)V^a\,.
\end{equation*}
The~$b$th blocks of~$V^aD(f)V^{-a}$ and~$D(\theta^a(f))$ agree whenever~$0\le b-a<L$. At most~$|a|$ blocks fail this condition, so
\begin{equation*}
    \|U(gt^a)U(ft^r)-U(g\theta^a(f)t^{a+r})\|_2\le 2\sqrt{|a|/L}\,.
\end{equation*}
For nonidentity elements, the shift gives trace zero if~$a\ne0$, and~$\rho$ does so if~$a=0$.

Exhaust~$G$ by finite sets, testing all pairs at each stage with~$L$ large enough that the errors tend to zero. Use the identity off each list. This gives a representation in the matrix ultraproduct with the regular trace. In the~$L^2$-space of the algebra it generates, the group unitaries form an orthonormal basis on which left multiplication acts as~$\lambda$. We obtain a normal embedding of~$L(G)$, and hence one into~$\R$ by embedding the matrices unitally into~$R$. Theorem~\ref{criterion} now applies.
\end{proof}

\section{A weighted reverse inclusion}\label{finite}

For a unital $*$-subalgebra~$A\subseteq M_d=M_d(\C)$, let~$E_A$ be the trace-preserving conditional expectation and put~$d_2(b,A)=\|b-E_A(b)\|_2$. We measure the failure of an inclusion~$B\subseteq A$ by the Haar average
\begin{equation*}
    \delta(B,A)=\int_{\U(B)}d_2(b,A)^2\,db\,.
\end{equation*}
All Haar measures are probability measures. Write~$\tau=d^{-1}\Tr_d$, where~$\Tr_d$ is the ordinary matrix trace. After a unitary change of basis we have
\begin{equation*}
    A=\bigoplus_j M_{r_j}\otimes 1_{s_j},\qquad
    \sum_j r_js_j=d,\qquad
    \Delta_A=\sum_j a_j e_j,\qquad a_j=\frac{r_j}{s_j}\,,
\end{equation*}
where~$e_j$ is the identity of the $j$th summand. Thom's ratio~$a_j$~\cite[proof of Theorem~4.2]{Thom} is the vector space dimension of this summand divided by the rank of~$e_j$. It converts Hilbert--Schmidt projection traces into matrix traces.

For~$m>0$ let~$\beta_m(a)=a/(a+m)$. The functions~$\beta_m$ take values in~$(0,1)$ on the positive half-line. Their variation with scale is given by
\begin{equation*}
    -m\,\partial_m\beta_m(a)=\beta_m(a)(1-\beta_m(a))\,.
\end{equation*}
This weight is largest at~$a=m$. It allows us to estimate the reverse inclusion near any prescribed scale.

\begin{lemma}\label{weighted}
Let~$B=u^*Au$ with~$u\in\U(M_d)$, and write~$\delta=\delta(B,A)$. For every~$m>0$, the elements~$x=\beta_m(\Delta_A)$ and~$z=x(1-x)$ satisfy
\begin{equation}\label{bounds}
    \|u^*xu-x\|_2^2\le 2\delta,\qquad
    \sup_{v\in\U(A)}d_2(zv,B)^2\le\delta\,.
\end{equation}
\end{lemma}

\begin{proof}
We first compare the two algebras block by block. Write~$f_i=u^*e_i u$. On the Hilbert space~$M_d$ with the \emph{unnormalized} Hilbert--Schmidt inner product, let~$P_j$ and~$Q_i$ be the orthogonal projections onto~$e_jA$ and~$f_iB$, respectively. Denote the ordinary trace on operators on this space by~$\Tr_{\op}$. Put
\begin{equation*}
    w_{ij}=\tau(f_i e_j),\qquad h_{ij}=d^{-1}\Tr_{\op}(Q_iP_j)\,.
\end{equation*}
Both arrays are nonnegative. The first measures the overlap of the block supports and the second measures the overlap of the two spaces of matrices. The row and column marginals of~$w$ coincide, since~$\tau(f_i)=\tau(e_i)$.

For left multiplication~$L_c$ by~$c\in M_d$ we have~$\Tr_{\op}(P_jL_c)=a_j\Tr_d(e_jc)$. Indeed, the matrices~$E_{kl}\otimes 1_{s_j}/\sqrt{s_j}$ form an orthonormal basis of~$e_jA$, and the sum of~$bb^*$ over this basis is~$a_j e_j$. Conjugation gives the corresponding identity for~$Q_i$. For instance, $Q_i\le L_{f_i}$ implies
\begin{equation*}
    \Tr_{\op}(Q_i P_j)\le\Tr_{\op}(L_{f_i}P_j)=a_j\Tr_d(e_j f_i)\,.
\end{equation*}
The other bound follows from~$P_j\le L_{e_j}$. Together they give
\begin{equation}\label{overlap}
    h_{ij}\le\min(a_i,a_j)w_{ij}\,.
\end{equation}

Viewed as a random Hilbert--Schmidt vector, a Haar unitary in~$B$ has second moment operator~$\sum_i a_i^{-1}Q_i$. The blocks are independent and centered, with the following covariances. The coefficients of block~$i$ in the conjugated basis are~$\sqrt{s_i}$ times the entries of a Haar unitary of size~$r_i$, whose entries have covariance matrix~$r_i^{-1}I$. Likewise, for~$y=\sum_j y_j e_j$ and a Haar unitary~$w\in\U(A)$, the second moment operator of~$yw$ is~$\sum_j |y_j|^2a_j^{-1}P_j$.

The squared norm of a unitary is~$1$ in normalized trace, and~$\|yw\|_2^2=\sum_j|y_j|^2\tau(e_j)$. To compute the squared distances, subtract the mean squared norms of the projections onto~$A$ and~$B$, respectively. For instance,
\begin{equation*}
    \int_{\U(B)}\|E_A(b)\|_2^2\,db
    =\frac1d\Tr_{\op}\left(\left(\sum_j P_j\right)\left(\sum_i a_i^{-1}Q_i\right)\right)
    =\sum_{i,j}\frac{h_{ij}}{a_i}\,.
\end{equation*}
Using~$\sum_i w_{ij}=\tau(e_j)$, we obtain
\begin{align}
    \delta&=\sum_{i,j}F_{ij},&
    F_{ij}&=w_{ij}-h_{ij}/a_i,\label{forward}\\
    \int_{\U(A)}d_2(yw,B)^2\,dw&=\sum_{i,j}|y_j|^2G_{ij},&
    G_{ij}&=w_{ij}-h_{ij}/a_j\,.\label{reverse}
\end{align}
In particular,~\eqref{overlap} makes both errors nonnegative at each pair of blocks.

We now compare the weighted reverse error with the forward error. Set~$x_i=\beta_m(a_i)$, $z_j=x_j(1-x_j)$, $t_{ij}=h_{ij}/a_i$ and~$d_{ij}=x_j-x_i$. Since
\begin{equation*}
    G_{ij}-F_{ij}=t_{ij}\left(1-\frac{a_i}{a_j}\right)
    =\frac{t_{ij}d_{ij}}{x_j(1-x_i)}\,,
\end{equation*}
multiplication by~$z_j$ gives
\begin{align}
    z_jG_{ij}
    &=z_jF_{ij}+t_{ij}d_{ij}-\frac{t_{ij}d_{ij}^2}{1-x_i}\notag\\
    &=(x_i-x_j^2)F_{ij}+w_{ij}d_{ij}-\frac{t_{ij}d_{ij}^2}{1-x_i}\,.\label{local}
\end{align}
Here we used~$t_{ij}=w_{ij}-F_{ij}$. The linear term in~\eqref{local} sums to zero by equality of the marginals. Thus
\begin{equation}\label{drift}
    \sum_{i,j}z_jG_{ij}+\sum_{i,j}\frac{t_{ij}d_{ij}^2}{1-x_i}
    =\sum_{i,j}(x_i-x_j^2)F_{ij}\le\delta\,.
\end{equation}
Both terms on the left are nonnegative. The second one controls the change of~$x$, because
\begin{equation*}
    \|u^*xu-x\|_2^2=\sum_{i,j}w_{ij}d_{ij}^2
    \le\sum_{i,j}F_{ij}+\sum_{i,j}\frac{t_{ij}d_{ij}^2}{1-x_i}\le 2\delta\,.
\end{equation*}

For the reverse inclusion take~$y=z^{1/2}$ in~\eqref{reverse}. By~\eqref{drift} the mean squared distance is at most~$\delta$. To make this estimate uniform, fix~$v\in\U(A)$ and factor~$zv=(yw)(yw^*v)$ using~$y\in Z(A)$. Each factor has norm at most~$1/2$. Comparing their product with the product of their conditional expectations onto~$B$ gives
\begin{equation*}
    d_2(zv,B)\le\tfrac12 d_2(yw,B)+\tfrac12 d_2(yw^*v,B)\,.
\end{equation*}
Square and integrate. Both~$w$ and~$w^*v$ are Haar distributed, so convexity gives the second bound in~\eqref{bounds}.
\end{proof}

\section{Central projections in matrix ultraproducts}\label{matrix}

\subsection{Local equality}

Write~$\Q=\prod_\omega M_{d_n}(\C)$. An \emph{internal} subalgebra~$A=[A_n]_\omega$ consists of the classes of all uniformly bounded sequences with entries in unital $*$-subalgebras~$A_n\subseteq M_{d_n}$. Then~$E_A([b_n]_\omega)=[E_{A_n}(b_n)]_\omega$, as one sees by testing against such sequences. In particular, an inclusion~$[B_n]_\omega\subseteq [A_n]_\omega$ implies
\begin{equation}\label{uniform}
    \lim_{n\to\omega}\sup_{b\in\U(B_n)}d_2(b,A_n)=0\,.
\end{equation}
Indeed, a sequence of maximizers represents an element of~$A$.

\begin{proposition}\label{localprop}
Let~$A=[A_n]_\omega\subseteq\Q$. For any sequence~$m_n>0$ put
\begin{equation*}
    x=[\beta_{m_n}(\Delta_{A_n})]_\omega,\qquad q=1_{(0,1)}(x)\,.
\end{equation*}
Then~$x\in Z(A)$. Every unitary~$u\in\Q$ satisfying~$u^*Au\subseteq A$ commutes with~$x$ and satisfies
\begin{equation*}
    x(1-x)A\subseteq u^*Au,\qquad qA=q(u^*Au)\,.
\end{equation*}
\end{proposition}

\begin{proof}
Centrality holds at each coordinate. Choose unitary lifts~$u_n$ and set~$B_n=u_n^*A_nu_n$, so~$[B_n]_\omega=u^*Au$. By~\eqref{uniform}, $\delta(B_n,A_n)\to_\omega 0$. Lemma~\ref{weighted} gives~$[x,u]=0$ and~$zv\in u^*Au$ for~$z=x(1-x)$ and every~$v\in\U(A)$. Unitaries lift to unitaries here by polar decomposition, extending the partial isometries within each finite algebra. Since unitaries linearly span~$A$, this proves~$zA\subseteq u^*Au$.

Now~$z\in Z(u^*Au)$ and~$q$ is its support. For~$a\in A$, the elements~$(z+k^{-1}1)^{-1}za$ belong to~$u^*Au$ and converge strongly to~$qa$. This proves the equality on~$q$. The formula for~$x$ makes no reference to~$u$.
\end{proof}

In particular, for a family~$S$ of such unitaries, every atom~$e$ of~$Z(A)\cap S'$ satisfies~$eA=e(u^*Au)$ for all~$u\in S$. To see this, lift~$e$ to projections~$e_n$ and choose~$m_n$ so that
\begin{equation*}
    \tau_n(e_n\beta_{m_n}(\Delta_{A_n}))=\tfrac12\tau_n(e_n)\,,
\end{equation*}
where~$\tau_n$ denotes normalized matrix trace. The function on the left is continuous with limits~$\tau_n(e_n)$ at zero and~$0$ at infinity. Since~$ex$ is scalar on the atom, $ex=e/2$, so~$e\le q$. Under the hypotheses of Theorem~\ref{criterion}, the witness~\eqref{witness} will exclude equality for~$u_0$ on every nonzero projection of~$Z(A)\cap S'$.

\subsection{The commutator and the choice of scale}

Identify~$M$ with its image in~$\Q$. Let~$s_1,\ldots,s_\ell$ be the images of a finite generating Kazhdan set of~$H$. Choose a Kazhdan constant~$0<\kappa\le1$ in the maximum norm convention. For~$A=\{s_1,\ldots,s_\ell\}'\cap\Q=P'\cap\Q$ we have
\begin{equation}\label{sg}
    \kappa\|b-E_A(b)\|_2\le\max_{1\le j\le\ell}\|[s_j,b]\|_2
    \qquad(b\in\Q)\,.
\end{equation}
Indeed, the conjugation representation on~$L^2(\Q)$ has fixed space~$L^2(A)$. The bounded polar truncations of each fixed vector are fixed and converge to it in~$L^2$. Apply the Kazhdan inequality to the orthogonal complement of this space. The same argument works in any tracial target.

In the normalization of~\cite[(1.1)]{ALT}, squaring~\eqref{sg} gives
\begin{equation*}
    \frac{1}{4\ell}\sum_{j=1}^{\ell}\|[s_j,b]\|_2^2
    \ge \eta\|b-E_A(b)\|_2^2
    \qquad(b\in\Q),\qquad \eta=\frac{\kappa^2}{4\ell}\in(0,1)\,.
\end{equation*}
This is a gap for the tuple in the ultraproduct. Theorem~B of Alekseev, Liu and Thom~\cite{ALT} therefore gives~$A=[A_n]_\omega$ with unital $*$-subalgebras~$A_n\subseteq M_{d_n}$. We need neither a coordinatewise spectral gap nor lifts representing~$H$. The theorem is applied only to~$P'\cap\Q$.

\begin{proof}[Proof of the increasing family in Theorem~\ref{criterion} for~$\Q$]
Write~$D=M'\cap\Q$ and~$C=Z(A)\cap D=Z(A)\cap S'$. By~\eqref{one}, $u^*Au\subseteq A$ for every~$u\in S$. For any choice of the scales in Proposition~\ref{localprop}, we thus have~$x\in C$.

Suppose that~$e\in C$ is a projection with~$eA=e(u_0^*Au_0)$. As~$e$ commutes with~$u_0$, we have~$e=u_0^*eu_0\in u_0^*Au_0$. The unitary~$v\in P'\cap M$ therefore satisfies~$ev\in eA\subseteq u_0^*Au_0$. Conjugating by~$u_0$ gives~$eu_0vu_0^*\in A$. Taking the commutator with~$h$ yields
\begin{equation*}
    eb=0,\qquad b=[u_0vu_0^*,h]\in M\setminus\{0\}\,.
\end{equation*}
Since~$e$ commutes with~$M$ and~$M$ is a factor, $E_M(e)=\tau(e)1$. Consequently
\begin{equation*}
    0=\|eb\|_2^2=\tau(b^*E_M(e)b)=\tau(e)\|b\|_2^2\,.
\end{equation*}
Hence~$e=0$. Applying this conclusion to~$q=1_{(0,1)}(x)$ shows that~$x$ is a projection for every sequence of scales.

We prescribe the trace before taking the ultralimit. For~$0<s<1$, choose~$m_n(s)$ by
\begin{equation}\label{scale}
    \tau_n\big(\beta_{m_n(s)}(\Delta_{A_n})\big)=s\,.
\end{equation}
The left side decreases continuously and strictly from~$1$ to~$0$ as the scale goes from~$0$ to~$\infty$. Thus the solution is unique and decreases with~$s$. The resulting projections~$p_s$ increase with~$s$ and have trace~$s$. Take~$p_0=0$ and~$p_1=1$. We have nested projection lifts
\begin{equation}\label{lift}
    p_{s,n}=1_{[m_n(s),\infty)}(\Delta_{A_n})\in Z(A_n)
    \quad(0<s<1),\qquad p_{0,n}=0,\quad p_{1,n}=1\,,
\end{equation}
since~$|1_{[1/2,1]}(r)-r|\le 2r(1-r)$ for~$0\le r\le 1$ and~$p_s(1-p_s)=0$.
\end{proof}

The normalization in~\eqref{scale} removes the dependence on the presentation of~$A$ inside~$\Q$. Indeed, for unital $*$-subalgebras~$A_0,B_0\subseteq M_d$, one has
\begin{equation}\label{comparison}
    \|\beta_m(\Delta_{B_0})-\beta_m(\Delta_{A_0})\|_2^2
    \le\delta(B_0,A_0)+\delta(A_0,B_0)\,.
\end{equation}
To verify this, use the blocks of~$B_0$ for the rows and those of~$A_0$ for the columns in~\eqref{overlap}--\eqref{reverse}. These formulas only use the two individual block decompositions. If their ratios are~$b_i,a_j$, respectively, then
\begin{equation*}
    w_{ij}\big(\beta_m(b_i)-\beta_m(a_j)\big)_+
    \le w_{ij}(1-a_j/b_i)_+\le F_{ij}\,.
\end{equation*}
Interchanging the roles bounds the opposite part by~$G_{ij}$. Sum and use that the squared difference of two numbers in~$[0,1]$ is at most their absolute difference.

If~$A=[B_n]_\omega$ also, apply~\eqref{uniform} in both directions and~\eqref{comparison} at~$m_n(s)$. The new contractions have the same class and their traces tend to~$s$ along~$\omega$. Adjusting the scale for~$B_n$ to give trace exactly~$s$ changes each contraction in~$1$-norm by precisely the trace discrepancy, by monotonicity. This also gives vanishing~$2$-norm error, since the contractions are ordered. Thus both presentations give the same~$p_s$.

\begin{corollary}\label{escape}
For any internal presentation of~$A=P'\cap\Q$ as above and every~$L>1$,
\begin{equation*}
    \lim_{n\to\omega}\sup_{m>0}\tau_n\big(1_{[m,Lm]}(\Delta_{A_n})\big)=0\,.
\end{equation*}
\end{corollary}
\begin{proof}
For~$a\in[m,Lm]$, $\beta_m(a)(1-\beta_m(a))\ge L/(1+L)^2$. If the limit were positive, choosing scales within~$1/n$ of the supremum in trace would give~$\tau(x(1-x))>0$, contrary to the projection property.
\end{proof}

\section{Amplification and independent projections}\label{tail}

\subsection{The relative commutant after amplification}

The image of a separable factor in~$\R$ lies in an ultraproduct of matrix subfactors. The remaining tensor factors enlarge the relative commutant, so centrality requires a separate argument. Compare Marrakchi's inclusion for the centers of central sequence algebras in a fixed tensor product~\cite[Lemma~5.3]{Marrakchi}.

\begin{lemma}\label{amplify}
Let~$P\subseteq\Q$ be a unital von Neumann subalgebra with separable predual and~$P'\cap\Q=[A_n]_\omega$. For finite von Neumann algebras~$N_n$ with faithful normal tracial states, put
\begin{equation*}
    \mathcal V=\prod_\omega(M_{d_n}\tp N_n)\,,
\end{equation*}
and regard~$\Q$ as a subalgebra via the first tensor factors. Then
\begin{equation*}
    P'\cap\mathcal V=[A_n\tp N_n]_\omega\,.
\end{equation*}
\end{lemma}

\begin{proof}
Choose a sequence of unitary generators~$s_j$ of~$P$ with unitary lifts~$s_{j,n}$. For each~$j$, the supremum of~$\|[s_{j,n},a]\|_2$ over~$a\in\U(A_n)$ tends to zero along~$\omega$, as is seen by choosing maximizers. Averaging~$s_{j,n}$ over this group thus changes it by~$o_\omega(1)$ in~$2$-norm. The averages commute with~$A_n$, so their amplifications commute with~$A_n\tp N_n$. This proves~$[A_n\tp N_n]_\omega\subseteq P'\cap\mathcal V$.

For the other inclusion put
\begin{equation*}
    e_{k,n}(b)=\left(\sum_{j=1}^k\|[s_{j,n},b]\|_2^2\right)^{1/2}
\end{equation*}
and use the same notation after amplification. We use the argument of~\cite[Lemma~3.1.1]{Jeong} with unitary generators in place of a dense sequence. Given~$\eps>0$, there are~$k$ and~$C>0$ such that on an~$\omega$-large set of indices,
\begin{equation}\label{error}
    d_2(b,A_n)\le C e_{k,n}(b)+\eps\|b\|_\infty
    \qquad(b\in M_{d_n})\,.
\end{equation}
Otherwise, for every~$k$ the inequality with~$C=k$ fails on an~$\omega$-large set. For each~$n$ take the largest such~$k\le n$ and a norm-one witness~$b_n$, setting both to zero if necessary. Then~$k\to_\omega\infty$ and~$e_{k,n}(b_n)\le1/k$ when~$k>0$. Thus~$[b_n]_\omega\in P'\cap\Q$ although its distance from~$[A_n]_\omega$ is at least~$\eps$. This contradiction proves~\eqref{error}.

The operator norm error in~\eqref{error} could accumulate if we applied it separately to all coefficients of a tensor. Instead we combine the coefficients into one random matrix. Fix~$n$ where~\eqref{error} holds, and take a contraction~$Y\in M_{d_n}\tp N_n$. Write~$Y=\sum_{i=1}^r a_i\otimes b_i$ by choosing an orthonormal basis~$(b_i)$ in~$L^2(N_n)$ for the span of its matrix entries. Applying~$\id\otimes\tau_{N_n}$ to~$Y^*Y$ and~$YY^*$ gives
\begin{equation*}
    \sum_i a_i^*a_i\le 1,\qquad \sum_i a_i a_i^*\le 1\,.
\end{equation*}
Let~$V=\sum_i g_i a_i$, where~$g_i$ are independent standard complex Gaussians with~$\E|g_i|^2=1$ and~$\E g_i^2=0$. Orthogonality and the identity~$E_{A_n\tp N_n}=E_{A_n}\otimes\id$ give
\begin{equation*}
    \E e_{k,n}(V)^2=e_{k,n}(Y)^2,\qquad
    \E d_2(V,A_n)^2=d_2(Y,A_n\tp N_n)^2\,.
\end{equation*}
The two Gaussian pairings and traciality give a dimension-independent fourth moment bound,
\begin{equation*}
    \E\tau_n(|V|^4)=
    \tau_n\left(\left(\sum_i a_i^*a_i\right)^2\right)
    +\tau_n\left(\left(\sum_i a_i a_i^*\right)^2\right)\le 2\,.
\end{equation*}

For~$K>0$, let~$W$ be the Hilbert--Schmidt metric projection of~$V$ onto the operator norm ball of radius~$K$. In singular vector bases the nearest matrix is obtained by clipping each singular value at~$K$, since off-diagonal entries only increase the squared distance to the diagonal matrix. Metric projection onto a closed convex set is nonexpansive, and here it commutes with unitary conjugation. Hence
\begin{equation*}
    e_{k,n}(W)\le e_{k,n}(V),\qquad
    \E\|V-W\|_2^2=\E\tau_n((|V|-K)_+^2)\le 2/K^2\,.
\end{equation*}
Apply~\eqref{error} to~$W$ and the triangle inequality in probability~$L^2$ to obtain
\begin{equation}\label{tensor}
    d_2(Y,A_n\tp N_n)\le C e_{k,n}(Y)+K\eps+\sqrt{2}/K\,.
\end{equation}
For a contraction in~$P'\cap\mathcal V$, take contractive lifts and pass to the ultralimit with~$K,\eps$ fixed. The first term vanishes for the chosen~$k,C$. Now let~$\eps\downarrow0$ and then~$K\to\infty$.
\end{proof}

\begin{proof}[Proof of the increasing family in Theorem~\ref{criterion} for~$\R$]
Fix bounded representatives in~$R$ of a countable generating family of~$\pi(M)$. In coordinate~$n$, choose an initial matrix tensor factor~$M_{d_n}$ in the infinite tensor product model of~$R$ so that conditional expectation onto it approximates the first~$n$ representatives there within~$1/n$ in~$2$-norm. Thus~$\pi(M)\subseteq\Q\subseteq\R$, and~$R=M_{d_n}\tp N_n$ at coordinate~$n$.

Apply Section~\ref{matrix} in~$\Q$. The lifts in~\eqref{lift} are central in~$A_n$. Lemma~\ref{amplify} for~$\pi(P)$ shows that the same projections~$p_s$ are central in~$\pi(P)'\cap\R$. They already commute with~$\pi(M)$.
\end{proof}

\subsection{Independent projections in every corner}

\begin{proof}[Completion of the proof of Theorem~\ref{criterion}]
In either target put~$D=\pi(M)'\cap\T$ and~$C=Z(\pi(P)'\cap\T)\cap D$. The increasing family in~$C$ already rules out atoms in~$Z(D)$. Indeed, for a putative atom~$e$, the function~$s\mapsto\tau(ep_s)$ is $1$-Lipschitz and takes only the values~$0$ and~$\tau(e)$, yet attains both.

To construct independent projections, read the binary digits of the dyadic partition defined by~$p_s$. Put
\begin{equation*}
    q_j=\sum_{a=1}^{2^{j-1}}
    \big(p_{2a/2^j}-p_{(2a-1)/2^j}\big)\qquad(j\ge1)\,.
\end{equation*}
The~$2^k$ joint atoms of~$q_1,\ldots,q_k$ are the differences of successive dyadic projections at level~$k$, each of trace~$2^{-k}$. Use~\eqref{lift} to define the corresponding projections~$q_{j,n}\in Z(A_n)$.

Enumerate~$S$, repeating entries if it is finite, and choose unitary lifts of their images in the matrix algebras. Let~$k(n)$ be the largest~$1\le k\le n$ for which the first~$k$ projections~$q_{j,n}$ commute within~$1/k$ in~$2$-norm with the first~$k$ lifted unitaries and each of the~$2^k$ binary patterns has trace within~$2^{-2k}$ of~$2^{-k}$. Use~$k(n)=0$ if necessary. Each fixed~$k$ passes both tests on an~$\omega$-large set, so~$k(n)\to_\omega\infty$.

For~$\alpha\in\{0,1\}^{\N}$ and~$k=k(n)>0$, let~$i_\alpha(n)$ be one plus the integer encoded by the first~$\lfloor\log_2 k\rfloor$ bits of~$\alpha$, with the empty word encoding zero. Thus each string selects one of the first~$k$ projections, and distinct strings eventually select distinct indices as~$k$ increases.

Set~$Q_\alpha=[q_{i_\alpha(n),n}]_\omega$, using zero when~$k(n)=0$. These projections commute with~$\pi(S)$ by the first test. They belong to~$C$ by coordinatewise centrality and, in~$\R$, Lemma~\ref{amplify}. For~$r$ distinct strings, each prescribed pattern of their digits is a union of~$2^{k-r}$ patterns on the first~$k$ digits on an~$\omega$-large set. Its trace differs from~$2^{-r}$ by at most~$2^{k-r}2^{-2k}$. In the limit each pattern therefore has trace~$2^{-r}$.

Finally let~$e\in D$ be a nonzero projection. The products~$w_F=\prod_{\alpha\in F}(2Q_\alpha-1)$ over finite sets~$F$ of strings form an orthonormal family in~$L^2(\T)$. Bessel's inequality implies that~$\tau(ew_F)\ne0$ for at most countably many~$F$. Discard all strings occurring in those sets. For the remaining continuum of strings all nonempty products have zero trace against~$e$. Expanding the products of~$eQ_\alpha$ and their complements in~$e$ now gives the same pattern probabilities for the normalized corner trace. Since~$eC\subseteq Z(eDe)$, this proves the assertion.
\end{proof}

\section{Tensor products and the geometry of embeddings}\label{consequences}

\subsection{Tensor products}

The center detected by the first tensor factor survives any choice of embedding of the tensor product.

\begin{corollary}\label{tensorcor}
Let~$M=L(G)$ be as in Theorem~\ref{main}. For any separable Connes-embeddable~$\II$ factor~$B$, the factor~$M\tp B$ is Connes-embeddable and satisfies the same conclusions about relative commutants as~$M$. In particular, there is a McDuff counterexample to Popa's problem.
\end{corollary}

\begin{proof}
Embed the two factors into separate tensor coordinates of~$(R\tp R)^\omega\cong\R$. Their images commute and the trace of each product factors, so the trace representation gives an embedding of the spatial tensor product.

For an arbitrary embedding into~$\T$, let~$D_M$ be the commutant of the first factor and~$D$ the joint commutant. The second factor lies in~$D_M$, whence~$Z(D_M)\subseteq Z(D)$. For every nonzero projection~$e\in D$ the same argument gives~$Z(eD_Me)\subseteq Z(eDe)$, since the compression of the second factor by~$e$ lies in~$eD_Me$ and has commutant~$eDe$ there. Apply Theorem~\ref{main} and take~$B=R$ for the last assertion.
\end{proof}

\subsection{Distances between cutdowns}

Brown's space~$\Hom(M,\R)$ consists of unitary conjugacy classes of embeddings. For a nonzero projection~$e\in\pi(M)'\cap\R$, let~$[\pi_e]$ denote the class of the cutdown~$a\mapsto e\pi(a)$ followed by a standard isomorphism~$e\R e\to\R$. Such isomorphisms are induced by coordinatewise isomorphisms of corners of~$R$ with~$R$, and the class is independent of the choice~\cite[Definitions~3.3.1--3.3.2 and Lemma~3.3.3]{Brown}. For~$0<\tau(e)<1$, Brown's convex structure gives
\begin{equation}\label{cut}
    [\pi]=\tau(e)[\pi_e]+(1-\tau(e))[\pi_{1-e}]
\end{equation}
by~\cite[Example~4.3]{Brown} or~\cite[Proposition~2.2(3)(a)]{Atkinson}.

Given a nonempty finite set~$E\subset\U(M)$, put
\begin{equation*}
    d_E([\rho],[\eta])=\inf_{w\in\U(\R)}\max_{s\in E}
    \|w\rho(s)w^*-\eta(s)\|_2\,.
\end{equation*}
Choose the generating sequence in~\cite[Definition~1.2]{Brown} to begin with the~$m=|E|$ elements of~$E$. Its first~$m$ squared weights are at least~$2^{-2m}$, so~$d_E\le 2^m d_{\mathrm{Br}}$ for the resulting Brown metric. In particular, $d_E$ is continuous in Brown's topology. On projections of equal trace in the algebra~$C$ of Theorem~\ref{criterion}, a single such test detects the size of their overlap.

\begin{proposition}\label{metric}
In Theorem~\ref{criterion} take~$\T=\R$ and let the finite set~$E\subset\U(M)$ contain the images of a finite generating Kazhdan set of~$H$ with constant~$\kappa$ as in~\eqref{sg}. If~$e,f\in Z(\pi(P)'\cap\R)\cap\pi(M)'$ are projections of equal trace~$t>0$, then
\begin{equation}\label{distance}
    \kappa\sqrt{1-\frac{\tau(ef)}{t}}
    \ \le\ d_E([\pi_e],[\pi_f])
    \le\ 2\sqrt{1-\frac{\tau(ef)}{t}}\,.
\end{equation}
\end{proposition}

The square root in~\eqref{distance} equals~$\|e-f\|_2/\sqrt{2t}$. Thus the cutdown map on this set of projections is bi-Lipschitz for the~$2$-norm and~$d_E$.

\begin{proof}
Lift~$e$ and~$f$ to projections~$e_n$ and~$f_n$ of trace exactly~$t$. This is possible in~$R$ since one can add or remove a subprojection of trace equal to the trace discrepancy, changing the lifts by a sequence tending to zero in~$2$-norm along~$\omega$. Choose partial isometries~$v_n$ from~$e_n$ to~$f_n$ and isomorphisms~$\sigma_n:f_nRf_n\to R$. Write~$v=[v_n]_\omega$ and let~$\sigma:f\R f\to\R$ be induced by~$(\sigma_n)$. Then~$\sigma\circ\operatorname{Ad}v$ is standard on~$e\R e$, so we may compare the representatives
\begin{equation*}
    a\longmapsto\sigma(v\pi(a)v^*),\qquad
    a\longmapsto\sigma(f\pi(a)f)\,.
\end{equation*}
As~$w$ ranges over~$\U(\R)$, $V=\sigma^{-1}(w)v$ ranges over all partial isometries from~$e$ to~$f$. For~$s\in E$,
\begin{equation*}
    V\pi(s)V^*-f\pi(s)f=[V,\pi(s)]V^*\,.
\end{equation*}
Right multiplication by~$V^*$ preserves the~$2$-norm here since~$[V,\pi(s)]e=[V,\pi(s)]$. Normalizing the trace on~$f\R f$ therefore gives
\begin{equation*}
    d_E([\pi_e],[\pi_f])
    =t^{-1/2}\inf_{V^*V=e,\,VV^*=f}\max_{s\in E}\|[V,\pi(s)]\|_2\,.
\end{equation*}

Put~$A=\pi(P)'\cap\R$. Since~$e$ and~$f$ are central in~$A$, the contraction~$E_A(V)=fE_A(V)e$ is supported on~$ef$. Orthogonality yields
\begin{equation*}
    \|V-E_A(V)\|_2^2=t-\|E_A(V)\|_2^2\ge t-\tau(ef)\,.
\end{equation*}
Now~\eqref{sg} gives the lower bound. For the upper bound choose~$V=ef+V_0$, where~$V_0$ maps~$e-ef$ onto~$f-ef$ by a partial isometry. The common part~$ef$ commutes with~$\pi(M)$, so~$\|[V,\pi(s)]\|_2\le 2\|V_0\|_2=2\sqrt{t-\tau(ef)}$.
\end{proof}

\begin{corollary}\label{brown}
For Jeong's factor~$M$, the space~$\Hom(M,\R)$ is nonempty and has no extreme points. Every nonempty face is nonseparable and infinite dimensional. For some finite~$E\subset\U(M)$ and~$\kappa>0$, every point is the midpoint of continuum many pairs whose endpoints are at~$d_E$-distance at least~$\kappa$ within each pair and at least~$\kappa/\sqrt{2}$ across distinct pairs.
\end{corollary}

\begin{proof}
Nonemptiness follows from Theorem~\ref{main}. Fix~$[\pi]$ and choose~$E,\kappa$ as in Proposition~\ref{metric}, independently of~$\pi$. Apply~\eqref{cut} to the independent trace-$1/2$ projections~$Q_\alpha$ of Theorem~\ref{criterion}. Each pair~$Q_\alpha,1-Q_\alpha$ has zero overlap. Any two projections from different pairs have overlap of trace~$1/4$. The lower bound in~\eqref{distance} gives the two asserted separations.

Every face containing~$[\pi]$ contains all these endpoints. It is therefore nonseparable, and~$[\pi]$ is not extreme. The latter also follows from Brown's factoriality criterion~\cite[Proposition~5.2]{Brown}. By Atkinson's dimension formula~\cite[Theorem~1.2(1)]{Atkinson}, the minimal face containing~$[\pi]$ is infinite dimensional since~$Z(\pi(M)'\cap\R)$ is diffuse.
\end{proof}


\begin{thebibliography}{BHV08}
\raggedright

\bibitem[ALT26]{ALT}
V. Alekseev, J. Liu, and A. Thom. \emph{Spectral gap, internality of relative commutants, and non-hyperlinear groups}. 2026. \arx{2609.37761v2}.

\bibitem[Atk18]{Atkinson}
S. Atkinson. Minimal faces and Schur's lemma for embeddings into~$R^{\U}$. \emph{Indiana Univ. Math. J.} \textbf{67} (2018), 1327--1340. \doi{10.1512/iumj.2018.67.7431}. \arx{1608.08189v1}.

\bibitem[BHV08]{BHV}
B. Bekka, P. de la Harpe, and A. Valette. \emph{Kazhdan's Property (T)}. New Mathematical Monographs~11. Cambridge University Press, 2008.

\bibitem[Bro11]{Brown}
N. P. Brown. Topological dynamical systems associated to~$\II$-factors. \emph{Adv. Math.} \textbf{227} (2011), 1665--1699. \doi{10.1016/j.aim.2011.04.003}. \arx{1010.1214v3}.

\bibitem[Gol20]{Goldbring}
I. Goldbring. On Popa's factorial commutant embedding problem. \emph{Proc. Amer. Math. Soc.} \textbf{148} (2020), 5007--5012. \doi{10.1090/proc/15141}. \arx{2003.10004v1}.

\bibitem[Jeo26]{Jeong}
Y. Jeong. \emph{On the ergodic Connes embedding problem}. 2026. \arx{2611.41739v1}.

\bibitem[KE26]{Elayavalli}
S. Kunnawalkam Elayavalli. \emph{50 open problems: Ultraproduct~$\II$ factors}. 2026. \arx{2511.20377v3}.

\bibitem[Mar18]{Marrakchi}
A. Marrakchi. Stability of products of equivalence relations. \emph{Compos. Math.} \textbf{154} (2018), 2005--2019. \doi{10.1112/S0010437X18007388}. \arx{1709.00357v2}.

\bibitem[Pet]{Peterson}
J. Peterson. \emph{Open problems}. \href{https://www.math.uwaterloo.ca/~j37peter/problems.html}{Problem U.6 (Popa)}.

\bibitem[Tho26]{Thom}
A. Thom. \emph{A conditional construction of a nonhyperlinear group and the centralizer problem}. 2026. \arx{2609.27795v1}.
\end{thebibliography}
\end{document}